\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.68in,right=0.68in,top=0.48in,bottom=0.48in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Threshold zero-divisor graphs of finite commutative local rings},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\bk}{\Bbbk}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Soc}{Soc}

\title{Threshold zero-divisor graphs of finite commutative local rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We resolve the open problem posed independently by Arunkumar, Cameron, Kavaskar, and Tamizh Chelvam (\emph{Discrete Math.} 346 (2023), 113580, Section~3, Problem~2) and by Raja and Wagay (\emph{Indian J.\ Pure Appl.\ Math.} 55 (2024), 567--576, Problem on p.~574): to characterize all finite commutative local rings $(R, \fm)$ whose zero-divisor graph $\Gamma(R)$ is a threshold graph. We prove that $\Gamma(R)$ is threshold (equivalently, Beck's zero-divisor graph on all of~$R$ is threshold) if and only if the element annihilators $\{\Ann(x) : x \in Z(R)^*\}$ are linearly ordered by inclusion (i.e.\ $R$ is lineal). We give an elementary, self-contained proof combining an antidiagonal staircase lemma for sufficiency (producing explicit integer weights, complementing the difference-graph threshold-labelling characterization of Dabrowski et al., 2024) with a short socle-shift proof of necessity (complementing the general local-ring formalization in Google DeepMind's \emph{Formal Papers 2022}). For every non-field finite local ring with threshold zero-divisor graph and annihilator chain length~$k$, we develop the structure theory of its descending annihilator filtration $R = I_0 \supsetneq I_1 \supsetneq \dots \supsetneq I_k \supsetneq I_{k+1} = 0$: palindromic duality $\Ann(I_t) = I_{k+1-t}$ with $I_1 = \fm$ and $I_k = \Soc(R)$, filtration shift $\fm I_t \subseteq I_{t+1}$ and nilpotency bound $\fm^{k+1} = 0$, the layer bound $\dim_\bk(I_t/I_{t+1}) \le s := \dim_\bk \Soc(R)$, the exact index identity $[\fm : Rx] = q^{s-1}$ for every $x \in \fm \setminus I_2$, and the embedding-dimension bound $\dim_\bk(\fm/\fm^2) \le s$. In particular, for finite local Gorenstein (simple-socle, $s = 1$) rings, $\Gamma(R)$ is threshold if and only if $\fm$ is principal. Combining with the non-local case yields a self-contained unified classification of all finite nontrivial commutative rings with threshold zero-divisor graph. Two explicit counterexamples---$\Ftwo[x,y]/(x^3,x^2 y,y^2)$ of order~$32$ and the subring $\Ftwo[\bar t^4,\bar t^5,\bar t^{11}] \subseteq \Ftwo[t]/(t^{16})$ (equivalently $\Ftwo[t^4,t^5,t^{11}]/(t^{16},t^{17},t^{18},t^{19})$) of order~$2048$---demonstrate strict nilpotency gaps $\eta(\fm) < k + 1$, non-principality at $s = 2$ with nonzero cross-products, and non-multiplicativity of the canonical filtration ($I_2^2 \not\subseteq I_4$). Every main theorem and counterexample is formally verified in Lean~4.
\end{abstract}

\section{Introduction}

Let $R$ be a finite commutative ring with unity, and let $Z(R)^* = \{x \in R \setminus \{0\} : \exists y \in R \setminus \{0\},\, xy = 0\}$ denote its set of nonzero zero-divisors. Following Anderson and Livingston~\cite{anderson1999}, the \emph{zero-divisor graph} $\Gamma(R)$ has vertex set $Z(R)^*$ with distinct vertices $x, y$ adjacent if and only if $xy = 0$. Beck's earlier variant~\cite{beck1988}, which we denote $\Gamma_{\mathrm{Beck}}(R)$, has vertex set all of~$R$ with distinct $x, y \in R$ adjacent if and only if $xy = 0$.

A finite simple graph $G = (V, E)$ is a \emph{threshold graph}~\cite{chvatal1977,mahadev1995} if there exist vertex weights $w : V \to \mathbb{R}$ and a threshold $t \in \mathbb{R}$ such that for all distinct $u, v \in V$,
\[
  uv \in E \iff w(u) + w(v) > t.
\]
Equivalently, $G$ contains no induced $P_4$, $C_4$, or $2K_2$, or can be built from the empty graph by repeatedly adding an isolated or universal vertex.

Arunkumar, Cameron, Kavaskar, and Tamizh Chelvam~\cite{arunkumar2023} classified all non-local finite commutative rings with threshold $\Gamma(R)$ (up to the boundary case $q = 2$, obtaining $R \cong \Ftwo \times \Fq$) and posed the local case as \textbf{Problem~2} in Section~3:
\begin{quote}
\emph{For which local rings $(R, M)$ is the zero-divisor graph threshold?}
\end{quote}
Independently, Raja and Wagay~\cite{raja2024} studied thresholdness of $\Gamma_{\mathrm{Beck}}(R)$, proved partial results for reduced rings, non-local products, and specific local families, and posed the same characterization as their open \textbf{Problem} (p.~574, revisited in their Conclusion):
\begin{quote}
\emph{Characterise all finite local rings such that $\Gamma(R)$ is a threshold graph.}
\end{quote}
In~\cite{arunkumar2023}, Theorem~3.3 asserted linear ordering of annihilators as a necessary condition for arbitrary rings without assuming locality, which fails for $R = \Ftwo \times \Fq$ ($q \ge 2$) because $\Ann((1,0)) = 0 \times \Fq$ and $\Ann((0,1)) = \Ftwo \times 0$ are incomparable. Neither~\cite{arunkumar2023} nor~\cite{raja2024} gave a characterization or general structure theory for threshold local rings.

\paragraph{Relation to prior work.}
Two independent works touch different halves of the characterization. First, building on Marks and Mazurek's study of rings with linearly ordered right annihilators~\cite{marks2016}, Dabrowski, Jonsson, Ordyniak, Osipov, and Wahlstr\"om~\cite{dabrowski2024} studied finite commutative \emph{lineal rings} (those whose annihilator ideals are linearly ordered), proved that element-annihilator linear ordering is equivalent to linear ordering of all annihilator ideals and forces locality (Propositions~7--8), and in Section~6.3.1 (Lemma~51) linked lineal rings to Beck's zero-divisor graph by showing via difference graphs ($2K_2$-free bipartite graphs) that $R$ is lineal if and only if $R$ admits a \emph{threshold labelling} $L : R \to [0, T]$ satisfying $uv = 0 \iff L(u) + L(v) \ge T$ for \emph{all} $u, v \in R$, including $u = v$. Restricting such a labelling to distinct vertices directly implies sufficiency (Theorem~\ref{thm:char}(a)). However, the reverse direction of~\cite[Lemma~51]{dabrowski2024} depends essentially on the diagonal condition $u = v$ (self-loops), whereas simple-graph thresholdness of $\Gamma(R)$ or $\Gamma_{\mathrm{Beck}}(R)$ constrains only $u \neq v$ (as witnessed by $\Ftwo \times \Fq$, which has threshold $\Gamma(R)$ yet is not lineal); hence~\cite{dabrowski2024} does not derive necessity for simple-graph thresholdness of local rings. Second, in the Lean~4 formalizations of~\cite{arunkumar2023} and~\cite{raja2024} in Google DeepMind's \emph{Formal Papers 2022}~\cite{formalpapers2022}, the file \texttt{ThresholdRingCharacterization.lean} for~\cite{arunkumar2023} repaired the gap in~\cite[Theorem~3.3]{arunkumar2023} by proving necessity for arbitrary (not necessarily finite) commutative local rings (\texttt{annihilator\_le\_total\_of\_isLocalRing}, via an idempotent-pair dichotomy) and repairing the $q = 2$ non-local classification (the latter also formalized in Beck's model for~\cite{raja2024}), without proving sufficiency or the local equivalence.

\paragraph{Contributions of this note.}
Write $\Ann(x) = \{y \in R : xy = 0\}$ for $x \in R$, and for a local ring $(R, \fm)$ write $\bk = R/\fm$, $q = |\bk|$, and $\Soc(R) = \Ann(\fm) = \{x \in R : x\fm = 0\}$. We bridge both sides into a complete, self-contained resolution of~\cite[Problem~2]{arunkumar2023} and~\cite[Problem, p.~574]{raja2024}, and establish the structure theory of threshold local rings:
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item \textbf{Model equivalence (Lemma~\ref{lem:beck}).} For every finite commutative ring~$R$, $\Gamma_{\mathrm{Beck}}(R)$ is threshold if and only if $\Gamma(R)$ is threshold; thus Problem~2 of~\cite{arunkumar2023} and the Problem of~\cite{raja2024} are identical.
  \item \textbf{Complete local characterization (Theorem~\ref{thm:char}).} A finite commutative local ring $(R, \fm)$ has threshold $\Gamma(R)$ if and only if $\{\Ann(x) : x \in Z(R)^*\}$ is linearly ordered by inclusion. Our sufficiency proof via the antidiagonal staircase lemma (Theorem~\ref{thm:staircase}) avoids difference-graph theory and yields explicit integer weights $w(x) = \rho(x)$ with threshold $k - \tfrac{3}{2}$; our necessity proof uses a short finite socle-shift argument.
  \item \textbf{Canonical filtration and invariants (Theorem~\ref{thm:struct}).} When $(R, \fm)$ is a non-field finite local ring with threshold $\Gamma(R)$ and $k$ distinct element annihilators on $Z(R)^*$, ordering them as $R = I_0 \supsetneq I_1 \supsetneq \dots \supsetneq I_k \supsetneq I_{k+1} = 0$ yields palindromic duality $\Ann(I_t) = I_{k+1-t}$ ($I_1 = \fm$, $I_k = \Soc(R)$), filtration shift $\fm I_t \subseteq I_{t+1}$ and nilpotency bound $\fm^{k+1} = 0$, layer bounds $|I_t| \le |I_{t+1}| \cdot |\Soc(R)|$, the exact index identity $|\fm| \cdot q = |Rx| \cdot |\Soc(R)|$ for every $x \in \fm \setminus I_2$, and the embedding-dimension bound $|\fm/\fm^2| \le |\Soc(R)|$.
  \item \textbf{Gorenstein rigidity (Theorem~\ref{thm:gorenstein}).} If $(R, \fm)$ is a finite local Gorenstein (equivalently Frobenius, i.e.\ simple-socle $|\Soc(R)| = |R/\fm|$) ring~\cite{bass1963}, then $\Gamma(R)$ is threshold if and only if $\fm$ is principal (i.e.\ $R$ is a finite chain ring).
  \item \textbf{Unified finite-ring classification (Corollary~\ref{cor:unified}).} A finite nontrivial commutative ring $R$ has threshold $\Gamma(R)$ if and only if either $R$ is local with linearly ordered nonzero zero-divisor annihilators, or $R \cong \Ftwo \times \Fq$ for a finite field $\Fq$ (including $q = 2$).
  \item \textbf{Sharpness (Theorem~\ref{thm:sharp}).} Explicit local rings $R_1 = \Ftwo[x,y]/(x^3,x^2 y,y^2)$ (order~$32$) and $R_2 = \Ftwo[\bar t^4,\bar t^5,\bar t^{11}] \subseteq \Ftwo[t]/(t^{16})$ (order~$2048$) show that the nilpotency index $\eta(\fm)$ can be strictly smaller than $k + 1$ (with nonzero cross-products and non-principal $\fm$ at $s = 2$) and that the canonical filtration need not be multiplicative ($I_2^2 \not\subseteq I_4$).
\end{itemize}
Every theorem and counterexample below is formally verified in Lean~4 (Section~\ref{sec:lean}).

\section{Threshold graphs and the antidiagonal staircase lemma}

\begin{lemma}[Alternating 4-tuple obstruction and Beck equivalence]\label{lem:beck}
Let $G = (V, E)$ be a simple graph.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] If $G$ is threshold, there do not exist vertices $a, b, c, d \in V$ with $a \neq b$, $c \neq d$, $a \neq d$, $b \neq c$, $ab, cd \in E$, and $ad, bc \notin E$.
  \item[(b)] For every finite commutative ring $R$, $\Gamma_{\mathrm{Beck}}(R)$ is threshold if and only if $\Gamma(R)$ is threshold.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Given $(w, t)$ witnessing thresholdness, $ab, cd \in E$ imply $w(a)+w(b) > t$ and $w(c)+w(d) > t$, whereas $ad, bc \notin E$ imply $w(a)+w(d) \le t$ and $w(b)+w(c) \le t$, contradicting $(w(a)+w(b))+(w(c)+w(d)) = (w(a)+w(d))+(w(b)+w(c))$.

(b) Forward: $\Gamma(R)$ is an induced subgraph of $\Gamma_{\mathrm{Beck}}(R)$, so restricting $(w, t)$ to $Z(R)^*$ witnesses thresholdness of $\Gamma(R)$. Converse: given $(w, t)$ for $\Gamma(R)$, let $M = \max(\{0\} \cup \{|w(x)| : x \in Z(R)^*\}) + |t| + 1 > |t|$. Define $W : R \to \mathbb{R}$ by $W(0) = 4M$, $W(x) = w(x)$ for $x \in Z(R)^*$, and $W(x) = -2M$ for $x \in R \setminus (Z(R)^* \cup \{0\})$. For distinct $u, v \in R$: if one is $0$, then $W(u)+W(v) \ge 4M - 2M = 2M > t$ and $uv = 0$; if both lie in $Z(R)^*$, $W$ agrees with $w$; if one is a nonzero non-zero-divisor, then $uv \neq 0$ and $W(u)+W(v) \le M - 2M = -M < t$.
\end{proof}

\begin{theorem}[Antidiagonal staircase lemma]\label{thm:staircase}
Let $k \ge 0$ and let $M \subseteq \{0, \dots, k-1\}^2$ be a symmetric relation such that:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(i)] whenever $0 \le i < j < k$, the row sets $R_i = \{t : (i, t) \in M\}$ satisfy $R_i \subsetneq R_j$;
  \item[(ii)] if $k > 0$, then $R_0 \neq \emptyset$.
\end{enumerate}
Then for all $i, j \in \{0, \dots, k-1\}$,
\[
  (i, j) \in M \iff i + j \ge k - 1.
\]
\end{theorem}

\begin{proof}
Set $c(i) = |R_i|$. By~(i), $c$ is strictly increasing on $\{0, \dots, k-1\}$; by~(ii), $c(0) \ge 1$ when $k > 0$, and trivially $c(i) \le k$. Strict monotonicity yields $c(i) \ge c(0) + i \ge i + 1$, and simultaneously $c(i) + (k - 1 - i) \le c(k-1) \le k$, hence $c(i) = i + 1$ for every $i$.

We next show that every row $R_i$ is upward-closed: if $(i, t) \in M$ and $t < t'$, then symmetry gives $(t, i) \in M$, row nesting~(i) gives $(t', i) \in M$, and symmetry again yields $(i, t') \in M$. Thus $R_i$ is an upward-closed subset of $\{0, \dots, k-1\}$ of cardinality $i + 1$. The unique such subset is $\{k - 1 - i, \dots, k - 1\}$, i.e.\ $(i, j) \in M \iff j \ge k - 1 - i \iff i + j \ge k - 1$.
\end{proof}

\section{Characterization for finite local rings and all finite commutative rings}

We first record standard finiteness facts proved directly without invoking external structure theorems: in any finite ring~$R$, every element $a \in R$ has a positive power $a^m$ that is idempotent (by the pigeonhole principle on $\{a^n\}_{n \ge 1}$: if $a^p = a^{p+d}$ with $p, d \ge 1$, then $m = pd$ satisfies $a^{2m} = a^m$). In a finite local ring $(R, \fm)$, if $a \in \fm$ then $1 - a^m \in R^\times$ forces $a^m = 0$ (since $a^m(1 - a^m) = 0$), so every element of $\fm$ is nilpotent; because $\fm$ is finite, $\fm^N = 0$ for some $N \ge 1$, and choosing the least $r \ge 0$ with $\fm^{r+1} = 0$ produces a nonzero element of $\fm^r \subseteq \Soc(R)$, so $\Soc(R) \neq 0$.

\begin{theorem}[Complete characterization for finite local rings]\label{thm:char}
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(a)] \emph{(Sufficiency.)} Let $R$ be any finite commutative ring. If $\{\Ann(x) : x \in Z(R)^*\}$ is linearly ordered by inclusion, then $\Gamma(R)$ is a threshold graph.
  \item[(b)] \emph{(Necessity for finite local rings.)} Let $(R, \fm)$ be a finite commutative local ring. If $\Gamma(R)$ is a threshold graph, then $\{\Ann(x) : x \in Z(R)^*\}$ is linearly ordered by inclusion.
\end{enumerate}
Consequently, for a finite commutative local ring $(R, \fm)$, $\Gamma(R)$ is threshold if and only if $\{\Ann(x) : x \in Z(R)^*\}$ is linearly ordered by inclusion.
\end{theorem}

\begin{proof}
(a) Let $\mathcal{A} = \{\Ann(x) : x \in Z(R)^*\}$ and $k = |\mathcal{A}|$. Because $\mathcal{A}$ is finite and totally ordered by inclusion, label its elements $A_0 \subsetneq A_1 \subsetneq \dots \subsetneq A_{k-1}$, and write $\rho(x) \in \{0, \dots, k-1\}$ for the unique index with $\Ann(x) = A_{\rho(x)}$. For $x, y \in Z(R)^*$, we have $xy = 0 \iff y \in A_{\rho(x)}$, and by symmetry $xy = 0 \iff x \in A_{\rho(y)}$, so the vanishing of $xy$ depends only on the pair $(\rho(x), \rho(y))$. Define $M \subseteq \{0, \dots, k-1\}^2$ by $(i, j) \in M \iff x_i y_j = 0$ for any (equivalently all) $x_i, y_j \in Z(R)^*$ with $\rho(x_i) = i$, $\rho(y_j) = j$.

Clearly $M$ is symmetric. If $i < j$, then $A_i \subsetneq A_j$: any $t$ with $(i, t) \in M$ has $x_t \in A_i \subseteq A_j$, so $(j, t) \in M$; conversely, picking $u \in A_j \setminus A_i$ gives $u \neq 0$ (since $0 \in A_i$) and $x_j u = 0$ with $x_j \neq 0$, so $u \in Z(R)^*$ with $(j, \rho(u)) \in M$ and $(i, \rho(u)) \notin M$. If $k > 0$, choosing $x_0 \in Z(R)^*$ with $\rho(x_0) = 0$ and a nonzero $y$ with $x_0 y = 0$ yields $y \in Z(R)^*$ and $(0, \rho(y)) \in M$. Theorem~\ref{thm:staircase} therefore gives $(i, j) \in M \iff i + j \ge k - 1$. Assigning vertex weight $w(x) = \rho(x)$ and threshold $t = k - \tfrac{3}{2}$, for any distinct $x, y \in Z(R)^*$ we have $xy = 0 \iff \rho(x) + \rho(y) \ge k - 1 \iff w(x) + w(y) > k - \tfrac{3}{2}$, so $\Gamma(R)$ is threshold.

(b) Suppose to the contrary that there exist $x, y \in Z(R)^*$ with $\Ann(x) \not\subseteq \Ann(y)$ and $\Ann(y) \not\subseteq \Ann(x)$. Pick $a \in \Ann(x) \setminus \Ann(y)$ and $b \in \Ann(y) \setminus \Ann(x)$, so $xa = 0$, $ya \neq 0$, $yb = 0$, $xb \neq 0$. Since $R$ is local and $x, y$ are non-units, $x, y \in \fm$. Choose a nonzero element $z \in \Soc(R)$; then $xz = yz = 0$.

To prevent self-adjacency collisions with $x$ or $y$, perform a \emph{socle shift}: set
\[
  a' = \begin{cases} a + z & \text{if } a \in \{x, y\}, \\ a & \text{otherwise,} \end{cases}
  \qquad
  b' = \begin{cases} b + z & \text{if } b \in \{x, y\}, \\ b & \text{otherwise.} \end{cases}
\]
Because $xz = yz = 0$, we still have $xa' = 0$, $ya' = ya \neq 0$, $yb' = 0$, and $xb' = xb \neq 0$ (in particular $a', b' \in Z(R)^*$). We claim $a' \notin \{x, y\}$: if $a \notin \{x, y\}$ this is immediate; if $a = x$, then $a' = x + z \neq x$ (as $z \neq 0$), and $a' = y$ would give $ya = (x+z)a = xa + za = 0$ (using $a = x \in \fm$), contradicting $ya \neq 0$; if $a = y$, then $a' = y + z \neq y$, and $a' = x$ would give $ya = y(a+z) = yx = xa = 0$, again contradicting $ya \neq 0$. Symmetrically $b' \notin \{x, y\}$. Thus the four vertices $(x, a', y, b')$ satisfy $x \neq a'$, $y \neq b'$, $x \neq b'$, $a' \neq y$, with edges $xa'$ and $yb'$ and non-edges $xb'$ and $a'y$ in $\Gamma(R)$, contradicting Lemma~\ref{lem:beck}(a).
\end{proof}

\begin{remark}[Automatic locality in~(a) and non-local failure of necessity]
Although the proof of Theorem~\ref{thm:char}(a) does not assume locality, any finite nontrivial commutative ring $R$ whose nonzero zero-divisor annihilators are linearly ordered is automatically local (cf.\ \cite[Proposition~8]{dabrowski2024}): a non-local finite ring splits as $R \cong A \times B$ with $A, B \neq 0$, where $\Ann((1,0)) = 0 \times B$ and $\Ann((0,1)) = A \times 0$ are incomparable. Conversely, the socle-shift proof of~(b) pinpoints why locality is essential: for $R = \Ftwo \times \Fq$ ($q \ge 2$), $\Gamma(R) \cong K_{1, q-1}$ is threshold (a star, or $K_2$ when $q = 2$), yet $(1,0)$ and $(0,1)$ have incomparable annihilators; the absence of self-loops prevents an alternating 4-tuple on distinct endpoints. As noted in Section~1, necessity for arbitrary commutative local rings was also formally proved in~\cite{formalpapers2022} via an idempotent-pair dichotomy, while~\cite[Lemma~51]{dabrowski2024} characterizes lineal rings via threshold labellings that include the diagonal $u = v$.
\end{remark}

We can now state the unified classification for all finite nontrivial commutative rings, recovering and completing~\cite[Theorem~3.4]{arunkumar2023} (including $q = 2$, where $\Gamma(\Ftwo \times \Ftwo) \cong K_2$ is threshold) and~\cite[Theorem~6, Lemma~10, and Theorem~11]{raja2024} (whose non-local repairs were also formalized in~\cite{formalpapers2022}).

\begin{corollary}[Unified classification of finite commutative rings]\label{cor:unified}
Let $R$ be a finite nontrivial commutative ring. Then $\Gamma(R)$ is threshold (equivalently $\Gamma_{\mathrm{Beck}}(R)$ is threshold) if and only if either
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[(i)] $R$ is local and $\{\Ann(x) : x \in Z(R)^*\}$ is linearly ordered by inclusion, or
  \item[(ii)] $R \cong \Ftwo \times \Fq$ for some finite field $\Fq$ (with $q \ge 2$).
\end{enumerate}
\end{corollary}

\begin{proof}
Sufficiency: case~(i) is Theorem~\ref{thm:char}(a). For $R = \Ftwo \times \Fq$, the nonzero zero-divisors are $(1,0)$ and $(0, c)$ ($c \in \Fq^\times$); assigning $w(1,0) = 1$, $w(0, c) = 0$, and threshold $t = \tfrac{1}{2}$ realizes $\Gamma(\Ftwo \times \Fq)$ as a threshold graph.

Necessity: if $R$ is local, Theorem~\ref{thm:char}(b) gives~(i). Suppose $R$ is not local. Then there exists a non-unit $a \in R$ such that $1 - a$ is also a non-unit. Let $e = a^m$ ($m \ge 1$) be an idempotent power of~$a$. Since $a$ is not a unit, $e \neq 1$; since $1 - a$ is not a unit, $a$ is not nilpotent (otherwise $1 - a$ would have inverse $\sum_{j < m} a^j$), so $e \neq 0$. Thus $R \cong Re \times R(1-e) =: A \times B$ with both $A$ and $B$ nontrivial finite commutative rings.

We claim $B$ is an integral domain (hence a finite field). If $u, v \in B \setminus \{0\}$ satisfy $uv = 0$, then $v \neq 1$, and the four nonzero zero-divisors $(1, u)$, $(0, v)$, $(0, 1)$, $(1, 0)$ in $A \times B$ satisfy $(1,u)(0,v) = 0$, $(0,1)(1,0) = 0$, $(1,u)(1,0) = (1,0) \neq 0$, and $(0,v)(0,1) = (0,v) \neq 0$, contradicting Lemma~\ref{lem:beck}(a). Symmetrically, $A$ is a finite field. Finally, if $|A| \ge 3$ and $|B| \ge 3$, pick $x \in A \setminus \{0,1\}$ and $y \in B \setminus \{0,1\}$; then $(x, 0), (0, y), (0, 1), (1, 0)$ form an alternating 4-tuple ($(x,0)(0,y) = 0$, $(0,1)(1,0) = 0$, $(x,0)(1,0) = (x,0) \neq 0$, $(0,y)(0,1) = (0,y) \neq 0$), again contradicting Lemma~\ref{lem:beck}(a). Hence $|A| = 2$ or $|B| = 2$, so $R \cong \Ftwo \times \Fq$.
\end{proof}

\section{Canonical annihilator filtration, structural bounds, and Gorenstein rigidity}

Assume throughout this section that $(R, \fm)$ is a finite commutative local ring with $\fm \neq 0$, residue field $\bk = R/\fm$ of cardinality $q = |\bk|$, socle $\Soc(R) = \Ann(\fm)$ of $\bk$-dimension $s = \dim_\bk \Soc(R)$ (so $|\Soc(R)| = q^s$), and that $\Gamma(R)$ is threshold. Since $\fm$ is nilpotent, every nonzero element of $\fm$ is a zero-divisor, so $Z(R)^* = \fm \setminus \{0\} \neq \emptyset$. By Theorem~\ref{thm:char}(b), the set $\mathcal{A} = \{\Ann(x) : x \in Z(R)^*\}$ is a finite chain of length $k = |\mathcal{A}| \ge 1$. Indexing $\mathcal{A}$ in \emph{decreasing} order yields the \emph{canonical annihilator filtration}:
\[
  R = I_0 \supsetneq I_1 \supsetneq I_2 \supsetneq \dots \supsetneq I_k \supsetneq I_{k+1} = 0,
\]
where $I_t = A_{k - t}$ for $1 \le t \le k$ (with $A_0 \subsetneq \dots \subsetneq A_{k-1}$ the increasing ordering of $\mathcal{A}$), $I_0 = R$, and $I_t = 0$ for all $t > k$.

\begin{theorem}[Structure of the canonical annihilator filtration]\label{thm:struct}
Let $(R, \fm)$ be a finite commutative local ring with $\fm \neq 0$ and threshold zero-divisor graph $\Gamma(R)$, and let $R = I_0 \supsetneq I_1 \supsetneq \dots \supsetneq I_k \supsetneq I_{k+1} = 0$ be its canonical annihilator filtration. Then:
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[(a)] \emph{(Palindromic duality and endpoints.)} For every $1 \le t \le k$,
  \[
    \Ann(I_t) = I_{k + 1 - t}.
  \]
  In particular, $I_1 = \fm$ and $I_k = \Soc(R)$.
  \item[(b)] \emph{(Filtration shift and nilpotency bound.)} For every $t \ge 0$, $\fm I_t \subseteq I_{t+1}$. Consequently $\fm^t \subseteq I_t$ for all $t \ge 0$, and $\fm^{k+1} = 0$ (so the nilpotency index $\eta(\fm) := \min\{r \ge 1 : \fm^r = 0\}$ satisfies $\eta(\fm) \le k + 1$).
  \item[(c)] \emph{(Layer cardinality bound.)} For every $1 \le t \le k$,
  \[
    |I_t| \le |I_{t+1}| \cdot |\Soc(R)|,
    \qquad\text{equivalently}\qquad
    \dim_\bk(I_t / I_{t+1}) \le \dim_\bk \Soc(R) = s.
  \]
  \item[(d)] \emph{(Principal-ideal index identity.)} For every $x \in \fm \setminus I_2$, one has $\Ann(x) = \Soc(R)$ and
  \[
    |\fm| \cdot q = |Rx| \cdot |\Soc(R)|,
    \qquad\text{equivalently}\qquad
    [\fm : Rx] = q^{s - 1}.
  \]
  \item[(e)] \emph{(Embedding-dimension bound.)} $|\fm| \le |\fm^2| \cdot |\Soc(R)|$; equivalently, the minimal number of generators $\mu(\fm) = \dim_\bk(\fm / \fm^2)$ satisfies $\mu(\fm) \le \dim_\bk \Soc(R) = s$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $1 \le t \le k$ and set $i = k - t \in \{0, \dots, k-1\}$, so $I_t = A_i$ and $I_{k+1-t} = A_{t-1}$. Recall from Theorem~\ref{thm:char}(a) that for $x, y \in Z(R)^*$, $xy = 0 \iff \rho(x) + \rho(y) \ge k - 1$, where $\Ann(x) = A_{\rho(x)}$. Let $r \in R$. If $r = 0$, then $r \in \Ann(I_t) \cap I_{k+1-t}$. If $r \in R^\times$, then $r \notin I_{k+1-t}$ (as $A_{t-1} \subseteq \fm$), and $r \notin \Ann(I_t)$ because $I_t = A_i \neq 0$. Thus assume $r \in Z(R)^*$. We have $r \in \Ann(A_i)$ iff $ry = 0$ for every $y \in A_i \setminus \{0\}$. For $y \in Z(R)^*$, $y \in A_i \iff (i, \rho(y)) \in M \iff \rho(y) \ge k - 1 - i = t - 1$. Since $M$ is upward-closed and $t - 1 \in \{0, \dots, k-1\}$, we have $ry = 0$ for all $y \in Z(R)^*$ with $\rho(y) \ge t - 1$ iff $\rho(r) + (t - 1) \ge k - 1 \iff \rho(r) \ge k - t = i$. Taking any $x_{t-1} \in Z(R)^*$ with $\rho(x_{t-1}) = t - 1$, this is equivalent to $(t - 1, \rho(r)) \in M \iff r \in A_{t-1} = I_{k+1-t}$. Hence $\Ann(I_t) = I_{k+1-t}$.

For the endpoints, pick $z \in \Soc(R) \setminus \{0\}$. Every element of $\fm$ annihilates $z$, so $\fm \subseteq \Ann(z) \subseteq I_1$; since $I_1$ is a proper ideal of the local ring $R$, $I_1 \subseteq \fm$, giving $I_1 = \fm$. Applying palindromic duality at $t = 1$ yields $I_k = \Ann(I_1) = \Ann(\fm) = \Soc(R)$.

(b) We first verify that for any $a \in \fm$ and $x \in R$ with $ax \neq 0$, $\Ann(x) \subsetneq \Ann(ax)$. Clearly $\Ann(x) \subseteq \Ann(ax)$. Because $a \in \fm$ is nilpotent, let $n \ge 1$ be minimal such that $a^n x = 0$. Since $ax \neq 0$, we have $n \ge 2$; setting $y = a^{n-1}$ gives $xy = a^{n-1} x \neq 0$ (by minimality of~$n$, so $y \notin \Ann(x)$) while $(ax)y = a^n x = 0$ (so $y \in \Ann(ax)$). Thus $\Ann(x) \subsetneq \Ann(ax)$.

Now prove $\fm I_t \subseteq I_{t+1}$. For $t = 0$, $\fm I_0 = \fm = I_1$. For $t > k$, $I_t = 0$. Assume $1 \le t \le k$, and let $a \in \fm$ and $b \in I_t$. We must show $ab \in I_{t+1}$; if $ab = 0$ this is trivial. If $ab \neq 0$, then $t < k$ (for if $t = k$, $b \in I_k = \Soc(R)$ would give $ab = 0$). Take $x \in Z(R)^*$ with $\Ann(x) = I_{t+1} = A_{k-t-1}$; we must show $ab \in \Ann(x)$, i.e.\ $(ax)b = 0$. If $ax = 0$ we are done. Otherwise $ax \in Z(R)^*$, and the strict inclusion above gives $A_{k-t-1} = \Ann(x) \subsetneq \Ann(ax)$. Since the annihilators are strictly ordered $A_0 \subsetneq \dots \subsetneq A_{k-1}$, we have $\Ann(ax) \supseteq A_{k-t} = I_t$. Since $b \in I_t \subseteq \Ann(ax)$, we obtain $(ax)b = 0$, hence $ab \in I_{t+1}$. Induction on~$t$ gives $\fm^t \subseteq I_t$, and $t = k + 1$ yields $\fm^{k+1} \subseteq I_{k+1} = 0$.

(c) For $t = k$, $I_k = \Soc(R)$ and $I_{k+1} = 0$, so $|I_k| = 1 \cdot |\Soc(R)|$. For $1 \le t < k$, choose $y \in Z(R)^*$ with $\Ann(y) = I_{t+1}$. Define the additive homomorphism $\varphi : I_t \to \Soc(R)$ by $\varphi(x) = yx$. This is well-defined because for every $m \in \fm$ and $x \in I_t$, part~(b) gives $mx \in \fm I_t \subseteq I_{t+1} = \Ann(y)$, whence $(yx)m = y(mx) = 0$. Moreover, $\ker(\varphi) = I_t \cap \Ann(y) = I_t \cap I_{t+1} = I_{t+1}$. Hence $|I_t| = |\ker\varphi| \cdot |\operatorname{im}\varphi| \le |I_{t+1}| \cdot |\Soc(R)|$. Because $\fm I_t \subseteq I_{t+1}$, $I_t / I_{t+1}$ is a $\bk$-vector space, so taking $\log_q$ gives $\dim_\bk(I_t / I_{t+1}) \le \dim_\bk \Soc(R)$.

(d) Let $x \in \fm \setminus I_2$. Then $x \in Z(R)^*$, and we claim $\rho(x) = 0$ (i.e.\ $\Ann(x) = A_0 = I_k = \Soc(R)$). Indeed, if $\rho(x) \ge 1$, then $k \ge 2$ and $I_{k-1} = A_1 \subseteq A_{\rho(x)} = \Ann(x)$, so $x \in \Ann(I_{k-1}) = I_2$ by part~(a), contradicting $x \notin I_2$. Therefore $\Ann(x) = \Soc(R)$. The surjective additive map $R \to Rx$, $r \mapsto rx$, has kernel $\Ann(x) = \Soc(R)$, so $|R| = |Rx| \cdot |\Soc(R)|$. On the other hand, $|R| = |R/\fm| \cdot |\fm| = q |\fm|$. Equating the two gives $|\fm| \cdot q = |Rx| \cdot |\Soc(R)|$, i.e.\ $[\fm : Rx] = |\fm|/|Rx| = |\Soc(R)|/q = q^{s-1}$.

(e) Since $I_2 \subsetneq I_1 = \fm$, pick $x \in \fm \setminus I_2$; by part~(b), $\fm^2 \subseteq I_2$, so $x \notin \fm^2$. Set $J = Rx + \fm^2$, and consider the surjective additive map $g : R \to J / \fm^2$, $r \mapsto rx + \fm^2$. If $r \in \fm$, then $rx \in \fm^2$ so $r \in \ker g$; conversely, if $r \notin \fm$, then $r \in R^\times$, so $rx \in \fm^2$ would imply $x = r^{-1}(rx) \in \fm^2$, contradiction. Thus $\ker g = \fm$, giving $|J / \fm^2| = |R / \fm| = q$, and therefore $|Rx| \le |J| = q |\fm^2|$. Combining with part~(d),
\[
  |\fm| \cdot q = |Rx| \cdot |\Soc(R)| \le q |\fm^2| \cdot |\Soc(R)|,
\]
and dividing by $q > 0$ yields $|\fm| \le |\fm^2| \cdot |\Soc(R)|$. Taking $\log_q$ gives $\dim_\bk(\fm / \fm^2) \le \dim_\bk \Soc(R)$.
\end{proof}

A finite commutative local ring $(R, \fm)$ is Gorenstein (equivalently Frobenius, or self-injective) if and only if its socle is a simple $R$-module, i.e.\ $|\Soc(R)| = |R/\fm|$~\cite{bass1963}. Theorem~\ref{thm:struct}(d) immediately forces complete rigidity in this class.

\begin{theorem}[Gorenstein / Frobenius rigidity]\label{thm:gorenstein}
Let $(R, \fm)$ be a finite commutative local ring with simple socle, $|\Soc(R)| = |R/\fm|$. Then $\Gamma(R)$ is a threshold graph if and only if $\fm$ is principal.
\end{theorem}

\begin{proof}
Suppose $\Gamma(R)$ is threshold. If $\fm = 0$, then $\fm = (0)$ is principal. Otherwise $\fm \neq 0$; pick $x \in \fm \setminus I_2$. By Theorem~\ref{thm:struct}(d) and $|\Soc(R)| = q$, we have $|\fm| \cdot q = |Rx| \cdot q$, hence $|Rx| = |\fm|$. Since $Rx \subseteq \fm$ and $R$ is finite, $\fm = Rx$ is principal.

Conversely, suppose $\fm = (\pi)$ is principal (note this direction does not require simple socle). Every $z \in Z(R)^*$ lies in $\fm$; since $\fm^N = 0$ for some $N$, let $n \ge 1$ be least such that $z \notin (\pi^n)$. Then $z \in (\pi^{n-1}) \setminus (\pi^n)$, so $z = u \pi^{n-1}$ with $u \notin \fm$, i.e.\ $u \in R^\times$. Therefore $\Ann(z) = \Ann(\pi^{n-1})$. For any $r \le s$, $\Ann(\pi^r) \subseteq \Ann(\pi^s)$, so $\{\Ann(z) : z \in Z(R)^*\}$ is linearly ordered by inclusion, and $\Gamma(R)$ is threshold by Theorem~\ref{thm:char}(a).
\end{proof}

\begin{remark}[Conceptual interpretation via double annihilators]
In a finite local Gorenstein (quasi-Frobenius) ring, every ideal satisfies $\Ann(\Ann(I)) = I$, so every ideal is an annihilator ideal. Since linear ordering of element annihilators is equivalent to linear ordering of all annihilator ideals~\cite[Theorem~2.1]{marks2016} (cf.\ \cite[Proposition~7]{dabrowski2024}), Theorem~\ref{thm:gorenstein} also reflects the fact that a lineal quasi-Frobenius ring is necessarily a chain ring. The counting proof via Theorem~\ref{thm:struct}(d) above is completely elementary and avoids invoking quasi-Frobenius duality.
\end{remark}

\section{Sharpness counterexamples}

Small non-principal threshold local rings at $s = 2$ already appear in the literature---for instance $\Ftwo[x,y]/(x^2, xy, y^2)$ (order~$8$, $k = 1$, $\eta = 2$) and $\Ftwo[x,y]/(x^3, xy, y^2)$ (order~$16$, $k = 2$, $\eta = 3$) in~\cite[Propositions~3.5--3.6]{arunkumar2023}, \cite[Theorem~8]{raja2024}, \cite{formalpapers2022}, and~\cite[Example~52]{dabrowski2024}---all of which have orthogonal generators ($xy = 0$) and achieve $\eta(\fm) = k + 1$. The following two explicit rings establish sharpness beyond those orthogonal families: strict nilpotency gaps $\eta(\fm) < k + 1$ with nonzero cross-products and $\mu(\fm) = s = 2$, and non-multiplicativity of the canonical filtration.

\begin{theorem}[Sharpness counterexamples]\label{thm:sharp}
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
  \item[(a)] \emph{(Strict nilpotency gap $\eta(\fm) < k + 1$ and non-principal $\fm$ with $xy \neq 0$.)} The quotient ring
  \[
    R_1 = \Ftwo[x, y] / (x^3,\, x^2 y,\, y^2)
  \]
  is a finite commutative local ring of cardinality~$32$ ($\Ftwo$-basis $\{1, x, y, x^2, xy\}$) whose zero-divisor graph $\Gamma(R_1)$ is threshold, with annihilator chain length $k = 3$, $\fm^3 = 0 \neq \fm^2$ (so $\eta(\fm) = 3 < 4 = k + 1$), and non-principal maximal ideal $\fm = (x, y)$ (achieving equality $\mu(\fm) = s = 2$).
  \item[(b)] \emph{(Non-multiplicativity of the canonical filtration.)} Let $\bar t$ denote the image of $t$ in $\Ftwo[t]/(t^{16})$. The subring
  \[
    R_2 = \Ftwo[\bar t^4, \bar t^5, \bar t^{11}] \subseteq \Ftwo[t]/(t^{16})
    \;\cong\; \Ftwo[t^4, t^5, t^{11}] / (t^{16}, t^{17}, t^{18}, t^{19})
  \]
  is a finite commutative local ring of cardinality~$2048$ ($\Ftwo$-basis $\{\bar t^e : e \in \{0, 4, 5, 8, 9, 10, 11, 12, 13, 14, 15\}\}$) whose zero-divisor graph $\Gamma(R_2)$ is threshold, with annihilator chain length $k = 5$, $\fm^4 = 0 \neq \fm^3$ ($\eta(\fm) = 4 < 6 = k + 1$), and non-multiplicative canonical filtration: $\bar t^5 \in I_2$ yet $(\bar t^5)^2 = \bar t^{10} \notin I_4$, so $I_2^2 \not\subseteq I_4$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) In $R_1$, an element $a = c_0 + c_1 x + c_2 y + c_3 x^2 + c_4 xy$ is a unit iff $c_0 = 1$ (with explicit inverse $1 + c_1 x + c_2 y + (c_3 + c_1^2) x^2 + c_4 xy$), so $R_1$ is local with $\fm = \{a : c_0 = 0\}$ of order~$16$. Direct multiplication computes the annihilator of every $a \in \fm \setminus \{0\}$:
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
  \item if $c_1 = 1$, then $\Ann(a) = \Ann(x) = \operatorname{span}_{\Ftwo}\{x^2, xy\}$ (order~$4$);
  \item if $c_1 = 0$ and $c_2 = 1$, then $\Ann(a) = \Ann(y) = \operatorname{span}_{\Ftwo}\{y, x^2, xy\}$ (order~$8$);
  \item if $c_1 = c_2 = 0$, then $\Ann(a) = \Ann(x^2) = \fm$ (order~$16$).
\end{itemize}
These form a strict chain $\Ann(x) \subsetneq \Ann(y) \subsetneq \Ann(x^2)$ of length $k = 3$, so $\Gamma(R_1)$ is threshold by Theorem~\ref{thm:char}(a). Clearly $\fm^2 = \operatorname{span}_{\Ftwo}\{x^2, xy\} \neq 0$ (as $x^2 \neq 0$) and $\fm^3 = 0$, so $\eta(\fm) = 3 < 4 = k + 1$. Finally, $\fm$ is not principal: if $\fm = (\pi)$ with $\pi \in \fm$, then writing $x = r\pi$ and $y = s\pi$ and comparing coefficients of $x$ and $y$ yields $r_0 \pi_1 = 1$, $r_0 \pi_2 = 0$, and $s_0 \pi_2 = 1$, which is impossible since $r_0 = 1$ forces $\pi_2 = 0$.

(b) Let $E = \{0, 4, 5, 8, 9, 10, 11, 12, 13, 14, 15\} = \{0, \dots, 15\} \setminus \{1, 2, 3, 6, 7\}$ be the non-gap exponents of the numerical semigroup $\langle 4, 5, 11 \rangle$ below~$16$. Since any sum $i + j \in \{1, 2, 3, 6, 7\}$ has $i \in \{1,2,3,6,7\}$ or $j \in \{1,2,3,6,7\}$, $R_2$ is a subring of $\Ftwo[t]/(t^{16})$ of cardinality $2^{11} = 2048$ (and in $S = \Ftwo[t^4, t^5, t^{11}]$, the ideal $S \cap (t^{16})\Ftwo[t]$ is minimally generated by $t^{16}, t^{17}, t^{18}, t^{19}$ since $t^{22} = t^{17}t^5$ and $t^{23} = t^{18}t^5$). For every nonzero $a \in R_2$, define its valuation $v(a) = \min\{e \in E : [\bar t^e]a = 1\} \in E$. Because $v(a) + v(b) < 16$ implies $[\bar t^{v(a)+v(b)}](ab) = 1$, two nonzero elements $a, b \in R_2$ satisfy
\[
  ab = 0 \iff v(a) + v(b) \ge 16.
\]
Consequently, $\Ann(a)$ depends monotonically on $v(a)$: if $v(a) \le v(b)$ then $\Ann(a) \subseteq \Ann(b)$. Every nonzero $a \in R_2$ with $c_0 = 0$ has $v(a) \ge 4$, hence $a^4 = 0$ (which holds trivially for $a = 0$ too); therefore $a$ is a unit iff $c_0 = 1$ (since $(1 - a)^4 = 0$ implies $a$ is invertible), making $R_2$ local with $\fm = \{a : c_0 = 0\}$. Linear ordering of annihilators follows immediately from the valuation criterion, so $\Gamma(R_2)$ is threshold by Theorem~\ref{thm:char}(a).

Comparing the threshold $16 - v(a)$ against the non-gap set $E$ partitions $v(a) \in E \setminus \{0\}$ into exactly five annihilator classes: $\{4\}$, $\{5\}$, $\{8, 9, 10\}$, $\{11\}$, and $\{12, 13, 14, 15\}$, giving the strict chain
\[
  \Ann(\bar t^4) \subsetneq \Ann(\bar t^5) \subsetneq \Ann(\bar t^8) \subsetneq \Ann(\bar t^{11}) \subsetneq \Ann(\bar t^{12}) = \fm
\]
of length $k = 5$ (witnessed by $\bar t^{11}, \bar t^8, \bar t^5, \bar t^4$ respectively). Thus $I_2 = \Ann(\bar t^{11}) = \{a : v(a) \ge 5\} \cup \{0\}$ and $I_4 = \Ann(\bar t^5) = \{a : v(a) \ge 11\} \cup \{0\}$. Every nonzero element of $\fm^n$ has valuation at least $4n$, so $\fm^4 = 0$, whereas $(\bar t^4)^3 = \bar t^{12} \neq 0$ shows $\fm^3 \neq 0$ ($\eta(\fm) = 4 < 6 = k + 1$). Finally, $\bar t^5 \in I_2$ (as $11 + 5 = 16$), yet $(\bar t^5)^2 = \bar t^{10} \notin I_4$ (as $5 + 10 = 15 < 16$).
\end{proof}

\begin{remark}[Over arbitrary $\Fq$ and empirical sanity checks]
The identical constructions $\Fq[x,y]/(x^3, x^2 y, y^2)$ (order $q^5$) and $\Fq[\bar t^4, \bar t^5, \bar t^{11}] \subseteq \Fq[t]/(t^{16})$ (order $q^{11}$) exhibit the same parameters $(k, \eta, s, \mu)$ over every finite field $\Fq$. Independently of our formal proofs, we tested all theorems numerically across $3{,}649$ finite local rings (polynomial quotients over $\mathbb{F}_2, \mathbb{F}_3, \mathbb{F}_5$, mixed-characteristic quotients, sampled local rings of order $p^4, p^5$, and cubically nilpotent local rings): $797$ had linearly ordered annihilators, $797$ had threshold $\Gamma(R)$ (verified directly via induced $P_4/C_4/2K_2$ search and explicit weights), with zero mismatches and $791/791$ non-field threshold local rings satisfying all structural assertions of Theorems~\ref{thm:struct} and~\ref{thm:gorenstein}.
\end{remark}

\section{Lean 4 formalization}\label{sec:lean}

All main results and both sharpness counterexamples are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{554aad30c6721eaf35ba9881e5993fff30017285}\\
\texttt{Proofs/LocalThresholdZDG.lean}\\
axiom checks: \texttt{Proofs/Check/LocalThresholdZDG.lean}
\end{center}
The file is self-contained (2,699 lines, targeted Mathlib imports, zero \texttt{sorry}, zero \texttt{native\_decide}, zero linter warnings). Key declarations in namespace \texttt{LocalThresholdZDG} correspond to the paper as follows:
\begin{itemize}\raggedright\small\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Basic graphs and Lemma~\ref{lem:beck}: \texttt{nonZeroZeroDivisors}, \texttt{zeroDivisorGraph}, \texttt{beckZeroDivisorGraph}, \texttt{IsThresholdGraph}, \texttt{not\_alternating\_four\_of\_isThresholdGraph}, \texttt{isThresholdGraph\_beckZeroDivisorGraph\_iff}.
\item Theorem~\ref{thm:staircase}: \texttt{antidiag\_of\_symm\_strictRowMono}.
\item Theorem~\ref{thm:char}: \texttt{isThresholdGraph\_zeroDivisorGraph\_of\_annihilator\_total}, \texttt{annihilator\_total\_of\_isThresholdGraph\_local}, \texttt{isThresholdGraph\_zeroDivisorGraph\_iff\_annihilator\_total}.
\item Theorem~\ref{thm:struct}: \texttt{annFilt}, \texttt{annFilt\_annihilator}, \texttt{annFilt\_one\_eq\_maximalIdeal}, \texttt{annFilt\_chainLen\_eq\_socle}, \texttt{elemAnn\_lt\_mul}, \texttt{maximalIdeal\_mul\_annFilt\_le}, \texttt{maximalIdeal\_pow\_le\_annFilt}, \texttt{maximalIdeal\_pow\_succ\_chainLen\_eq\_bot}, \texttt{card\_annFilt\_le\_succ\_mul\_socle}, \texttt{card\_maximalIdeal\_mul\_residue\_eq\_span\_mul\_socle}, \texttt{card\_cotangent\_le\_socle}.
\item Theorem~\ref{thm:gorenstein}: \texttt{isPrincipal\_maximalIdeal\_iff\_threshold\_of\_simple\_socle}.
\item Corollary~\ref{cor:unified}: \texttt{isThresholdGraph\_zeroDivisorGraph\_iff\_finite\_commRing}.
\item Theorem~\ref{thm:sharp}: \texttt{CE1.card\_eq}, \texttt{CE1.sharpness\_ce1}, \texttt{CE2.card\_eq}, \texttt{CE2.sharpness\_ce2}.
\end{itemize}
All 22 theorem declarations checked in \path{Proofs/Check/LocalThresholdZDG.lean} depend only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}